\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\ex}{ex}
\title{An exact finite Tur\'{a}n theorem for color-respecting\\ transversal clique replacements}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Replace each vertex of a graph \(F\) by a clique containing one vertex of each of \(s\) colors, and completely join the replacement cliques along the edges of \(F\). We determine the exact minimum number of missing edges in a vertex-colored graph avoiding this color-respecting pattern, with arbitrary color-class sizes and a prescribed maximum transversal-clique packing. The answer reduces to the ordinary finite Tur\'{a}n number of \(F\). For equal color sizes and \(F\) a clique, this removes the additive error from the vertex-colored edge bound of Chen, Deng, Hou, Liu and Zhang.
\end{abstract}

\section{The exact reduction}
Let \(F\) be a finite simple graph with at least one edge, and let \(s\ge2\). In the pattern \(F[K_s]\), each vertex of \(F\) has a replacement clique with one vertex of each color. An edge of \(F\) requires every edge between the corresponding replacement cliques. Copies preserve colors and need not be induced. The host graph has color classes \(V_1,\ldots,V_s\) with sizes \(0\le n_1\le n_2\le\cdots\le n_s\). Edges within a color class are permitted. A transversal clique has one vertex of each color. We count missing edges relative to the complete graph on the whole host vertex set. Write
\[
 A_F(m)=\binom m2-\ex(m,F),
\]
where \(\ex(m,F)\) is the ordinary maximum edge count of an \(m\)-vertex graph with no subgraph isomorphic to \(F\), including any isolated vertices of \(F\).

\begin{theorem}\label{thm}
\
Consider color-respecting \(F[K_s]\)-free graphs with maximum transversal-clique packing size \(m\). Their minimum missing-edge count is
\begin{equation}\label{answer}
 A_F(m)+(n_1-m)n_2,\qquad 0\le m\le n_1.
\end{equation}
The formula also holds when the forbidden pattern is a color-respecting subgraph \(P\) of \(F[K_s]\) on its full vertex set, provided \(P\) retains each replacement clique and its restriction to color \(1\) is \(F\).
\end{theorem}

\paragraph{Construction.}
Choose \(m\) active vertices of color \(1\), and put an \(F\)-free extremal graph on these vertices. Remove all edges between inactive vertices of \(V_1\) and \(V_2\), and retain every other edge not internal to the active set. Each active vertex can be assigned a distinct vertex from each other class, producing \(m\) disjoint transversal cliques. No inactive vertex can be in one. A copy of \(P\) would force an \(F\) on active color-\(1\) vertices, so the construction avoids \(P\). Its count is \eqref{answer}.

\paragraph{Missing edges within the packing.}
Fix a maximum packing of size \(m\). The auxiliary graph on these cliques joins two cliques exactly when every pair between them is an edge of the host. If it contained \(F\), the host would contain \(F[K_s]\), and thus \(P\). It follows that at least \(A_F(m)\) pairs of packed cliques are not fully joined. Let the physical number of missing edges between packed cliques be \(A_F(m)+S\), where \(S\ge0\). In particular, \(S\) bounds from above the total excess obtained by counting, for each nonadjacent pair of packed cliques, every physical missing edge except the first. Let \(H\ge1\) be the largest integer for which \(\binom H2\le S\).

\paragraph{The cover exchange.}
Call vertices outside the packing residual. For a set \(U\) of one residual vertex of each color, let \(e_U\) be its number of missing edges, and let \(h(U)\) count packed cliques having every cross-clique pair of distinct colors joined to \(U\). Call those cliques compatible with \(U\). Maximality gives \(e_U\ge1\). If there is a compatible clique and the missing-edge graph of \(U\) is bipartite, its two independent parts can each be supplemented by the missing colors from that one packed clique, making two disjoint transversal cliques instead of one. Hence \(h(U)>0\) implies \(e_U\ge3\).

Let \(p\) be the minimum vertex-cover size of the missing-edge graph of \(U\), and suppose \(p\le h(U)\). Then \(p\ge2\) because the missing-edge graph is not bipartite. Fix the \(p\) colors of a minimum cover. On any \(p\) distinct compatible cliques, assign these colors by a bijection and extract the vertex of the assigned color from each clique. If the extracted vertices form a clique, replace them in their original cliques by their same-color vertices of \(U\). The extracted vertices and the remaining vertices of \(U\) then form another transversal clique: the uncovered portion of \(U\) is a clique and the mixed pairs are present by compatibility. This would replace \(p\) packed cliques by \(p+1\), which is impossible.

Thus every assignment produces a missing edge among the extracted vertices. A given missing edge of distinct colors from two of the chosen packed cliques has probability at most \(1/[p(p-1)]\) of being selected in a uniform color assignment. Consequently the \(p\) cliques have at least \(p(p-1)\) missing edges between them. Average over all \(p\)-subsets of the \(h(U)\) compatible cliques to obtain at least \(2\binom{h(U)}2\) missing edges between compatible cliques. There are at most \(\binom{h(U)}2\) first missing edges to subtract from these pairs, so \(S\ge\binom{h(U)}2\). In particular if \(h(U)>H\), then \(p>h(U)\) and
\begin{equation}\label{cover}
 e_U-1\ge h(U).
\end{equation}
Here \(p\le e_U\) by taking one endpoint of each missing edge.

\paragraph{Charge the residual vertices.}
Put \(z_i=n_i-m\). If \(z_1=0\), the packing bound suffices. Otherwise randomly order the residual vertices of each color independently, and form \(z_1\) disjoint sets \(U\) by taking vertices in the same positions in the first \(z_1\) slots. A given pair of residual vertices in distinct colors \(i,j\) is aligned with probability
\[
 \frac{z_1}{z_i z_j}\le\frac{1}{z_2}.
\]
Thus the number of missing edges between residual vertices is at least \(z_2\,\mathbb E\sum_U e_U\). The number of missing edges between packed and residual vertices is at least \(\sum_U(m-h(U))\) for every outcome, since each incompatible pair of cliques or sets contributes a distinct missing edge. These two edge counts and the original packing count are disjoint.

If \(h(U)=0\), the quantity \(z_2(e_U-1)-h(U)\) is nonnegative. If \(0<h(U)\le H\), it is at least \(2z_2-H\). If \(h(U)>H\), it is nonnegative by \eqref{cover} and \(z_2\ge1\). Combining the edge counts gives the lower bound
\[
 A_F(m)+z_1(m+z_2)+S+z_1\min(0,2z_2-H).
\]
When \(H\le2z_2\), the last two terms are nonnegative. When \(H>2z_2\), we have
\[
 S\ge\binom H2\ge z_2H\ge z_1(H-2z_2),
\]
so they are again nonnegative. Since \(m+z_2=n_2\), this proves Theorem~\ref{thm}.

\section{Consequences and the earlier colored bound}
Without prescribing a packing size, minimize \eqref{answer} over \(0\le m\le n_1\). If \(F\) has no isolated vertices, \(\ex(m,F)\) is nondecreasing in \(m\), since adding an isolated vertex cannot create \(F\). The increment of \eqref{answer} from \(m\) to \(m+1\) is then at most \(m-n_2<0\) when \(m<n_1\). Hence all extremal graphs have a packing covering a smallest color class, and their minimum number of missing edges is \(A_F(n_1)\). This reduction applies to all ordinary tree, cycle, and clique skeletons. With isolated vertices in \(F\), the general prescription is the explicit minimization, without assuming monotonicity.

\begin{corollary}
For equal color sizes \(n\), the maximum edge count with no clique containing exactly \(t\) vertices of each color, \(t\ge2\), is
\[
 \binom{sn}{2}-\binom n2+t_{t-1}(n),
\]
where \(t_r(n)\) is the number of edges of the balanced \(r\)-partite Tur\'{a}n graph on \(n\) vertices. Every extremal graph has a perfect packing by transversal cliques. For each such packing the auxiliary graph is an ordinary Tur\'{a}n extremal graph, with exactly one physical missing edge per nonedge of the auxiliary graph and no other missing edges.
\end{corollary}
Indeed, take \(F=K_t\). Equality in the packing count forces the described structure. The upper bound proved in Chen, Deng, Hou, Liu and Zhang \cite[Theorem 2.1 and \S2.3]{CDHLZ} has a linear additive error for this edge problem; their displayed construction has the exact value above. Their results on the degree-square norm and crossing triangles concern different objectives. Our argument does not decide any ordinary Tur\'{a}n number that remains unknown.

If all colors have equal size \(n\) but the forbidden clique demands different positive multiplicities \(t_1,\ldots,t_s\), let \(T=\max_i t_i\ge2\). The minimum missing count with packing size \(m\) is \(A_{K_T}(m)+(n-m)n\), because the balanced \(K_{sT}\) contains the required clique and the construction can put the Tur\'{a}n graph in a color with requirement \(T\). The unrestricted minimum is \(A_{K_T}(n)\). We do not claim this conclusion for unequal color sizes and unequal requirements simultaneously.

\section{A direct two-color check and finite examples}
For two colors of sizes \(a\le b\) forbidding a clique with two vertices of each color, let \(m\) be the maximum size of a matching across the colors. The maximum edge count from \eqref{answer} is
\[
 \binom a2-\binom m2+\binom b2+mb.
\]
One can also count directly. Place the matched pairs in seats, and arbitrarily seat the remaining \(a-m\) left vertices with distinct unmatched right vertices. There are \(b-a\) unseated right vertices. A pair of matched seats has at most three cross-seat edges by the forbidden clique. A matched and an unmatched seat also have at most three, since both color-crossing edges would give an augmenting path. A pair of unmatched seats has at most two. An unseated right vertex has at most two edges to a matched seat and at most one to an unmatched seat. Including the \(m\) within-seat edges and all possible edges between unseated vertices gives
\[
 m+3\binom a2-\binom{a-m}2+(b-a)(a+m)+\binom{b-a}2,
\]
which simplifies to the formula above. For \(a=b=n\) and \(m=n-z\), it is \((3n^2-n-z(z+1))/2\).

The following lists the exact minimum missing counts in order \(m=0,\ldots,n_1\). They can also be reproduced by exhaustive enumeration of these small hosts, maximizing the packing independently.
\begin{center}
\begin{tabular}{lll}
Skeleton & Color sizes & Minimum missing counts\\ \hline
\(K_2\) & \((2,3)\) & \(6,3,1\)\\
\(K_2\) & \((2,2,2)\) & \(4,2,1\)\\
\(K_2\) & \((1,2,3)\) & \(2,0\)\\
\(P_3\) & \((3,3)\) & \(9,6,3,2\)\\
\(K_3\) & \((3,3)\) & \(9,6,3,1\)\\
\(K_2\sqcup K_1\) & \((3,3)\) & \(9,6,3,3\)
\end{tabular}
\end{center}
None of the computations is used in the proof.

\noindent AI tools used: ChatGPT
\end{document}